\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\cD}{\mathcal{D}}

\newcommand{\cK}{\mathcal{K}}
\newcommand{\eu}{\phi_{\mathrm E}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{res}}

\begin{document}

\hypersetup{pdftitle={The series sum b^{3n}/(b^{2n}-1)^3 is irrational},pdfauthor={Shawn Krisman}}
\title[Reciprocal cubes at $t=b+1/b$]{The series $\sum_{n\ge1}b^{3n}/(b^{2n}-1)^3$ is irrational for every integer
$b\ge2$}

\author{Shawn Krisman}


\begin{abstract}
Let $b\ge2$ be an integer. We prove that $\sum_{n\ge1}b^{3n}/(b^{2n}-1)^3$ is irrational. Equivalently, the Lambert
series $\sum_{d\ \mathrm{odd}}(d^2-1)/(b^d-1)$ is irrational, and so is $\sum_{n\ge1}U_n^{-3}$ for the sequence
$U_0=0$, $U_1=1$, $U_{n+1}=(b+b^{-1})U_n-U_{n-1}$. For the sequences $U_{n+1}=PU_n-U_{n-1}$ with an integer $P\ge3$ the
corresponding statement was proved earlier, with a Hankel determinant and the Galois norm of a real quadratic field.
Here the parameter $b+b^{-1}$ is rational and there is no Galois conjugate. Its role is taken by the $b$-adic places,
which recover only five sixths of what the conjugate gave. The difference is made up by a new and essentially sharp
bound for the cyclotomic denominators of the Hankel determinants, obtained from a local analysis at roots of unity in
which clustered poles become equally spaced points. The final inequality holds with a margin of about one half of one
percent. The numbers $\sum_nU_n(T)^{-3}$, $U_{n+1}=TU_n-U_{n-1}$, form a family in the real parameter $T\ge2$ whose value at
$T=2$ is $\zeta(3)$; we conjecture that they are irrational for every rational $T\ge2$. The proof is formalised in Lean~4 with Mathlib.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\begin{theorem}\label{thm:main}
For every integer $b\ge2$ the number
\[
\Xi_b=\sum_{n\ge1}\frac{b^{3n}}{(b^{2n}-1)^3}
\]
is irrational.
\end{theorem}

Expanding $(1-b^{-2n})^{-3}$ and collecting terms gives
$8\,\Xi_b=\sum_{d\ \mathrm{odd}}(d^2-1)/(b^d-1)$, so Theorem~\ref{thm:main} is a statement about a Lambert series
with a quadratic weight on the odd integers. In terms of the $q$-zeta values
$\zeta_q(1)=\sum_{n}q^n/(1-q^n)$ and $\zeta_q(3)=\sum_nn^2q^n/(1-q^n)$ it reads
\[
8\,\Xi_b=\zeta_{1/b}(3)-4\,\zeta_{1/b^2}(3)-\zeta_{1/b}(1)+\zeta_{1/b^2}(1)\notin\QQ .
\]

\begin{corollary}\label{cor:main}
The numbers $\sum_{n\ge1}8^n/(4^n-1)^3$, $\sum_{n\ge1}27^n/(9^n-1)^3$ and $\sum_{d\ \mathrm{odd}}(d^2-1)/(2^d-1)$ are
irrational.
\end{corollary}

\subsection*{A family through $\zeta(3)$}
For a real number $T\ge2$ let $U_0(T)=0$, $U_1(T)=1$ and $U_{n+1}(T)=TU_n(T)-U_{n-1}(T)$; so $U_n(T)$ is the Chebyshev
polynomial of the second kind $U_{n-1}(T/2)$, and $U_n(T)\ge n$. Put
\[
Z(T)=\sum_{n\ge1}\frac1{U_n(T)^3}.
\]
For rational $T$ every term is rational, so the irrationality of $Z(T)$ is a natural question. The function $Z$ is
continuous and decreasing on $[2,\infty)$, from $Z(2)=\zeta(3)$ down to $1$, since $U_n(2)=n$.
\begin{itemize}
\item At $T=2$: $Z(2)=\zeta(3)\notin\QQ$ by Ap\'ery's theorem \cite{Ape79}.
\item At an integer $T=P\ge3$: $U_n(P)$ is the Lucas sequence of the quadratic unit $\eta=(P+\sqrt{P^2-4})/2$, and
$Z(P)\notin\QQ$ \cite{KriL}; for $P=3$, $U_n(3)=F_{2n}$.
\item At $T=b+b^{-1}$ with an integer $b\ge2$: $U_n(T)=(b^n-b^{-n})/(b-b^{-1})$, so
$Z(b+b^{-1})=(b-b^{-1})^3\,\Xi_b$, and Theorem~\ref{thm:main} says $Z(b+b^{-1})\notin\QQ$. The first case is
$Z(5/2)=\tfrac{27}8\sum_n8^n/(4^n-1)^3$.
\end{itemize}

\begin{conjecture}\label{conj:family}
$Z(T)$ is irrational for every rational $T\ge2$.
\end{conjecture}

The even powers behave differently. With $x=(T+\sqrt{T^2-4})/2$ and $q=x^{-2}$, the series
$\sum_nU_n(T)^{-2s}$ is a quasi-modular form evaluated at $q$, and Nesterenko's theorem \cite{Nes96} shows, as in
\cite{DNNS97}, that it is transcendental for every algebraic $T>2$. The odd powers are not of this kind, and no modular
method is available for them.

\subsection*{Related results}
For $q$-analogues of $\zeta(3)$ the refereed literature has dimension estimates for the space spanned by $1$ and the
values $\zeta_q(2k+1)$ when $1/q$ is an integer \cite{KRZ06}, $\zeta_q(1)$ is irrational (Erd\H{o}s for $q=\frac12$, P.~Borwein \cite{Bor91} in general), and so
is $\zeta_q(2)$; see \cite{PVA07} for proofs, references and irrationality measures. An unrefereed AI-assisted preprint with a Lean formalisation \cite{UPL} claims that $\zeta_{1/p}(3)$ is
irrational for every integer $p\ge2$, with a moving-denominator Hankel determinant; its scope explicitly excludes
other $q$. Our method descends from that construction through \cite{Kri26,KriL}. Theorem~\ref{thm:main} does not follow
from it: $\Xi_b$ combines weights $3$ and $1$ at the two nomes $1/b$ and $1/b^2$.

\subsection*{The method}
We use the Hankel determinant $\Delta_K(X)$ of \cite{KriL} for the sign $Q=1$, specialised at the rational point
$t=1/b$ instead of the inverse of a quadratic unit. If $\Xi_b$ were rational, a suitable multiple of $\Delta_K(\Xi_b)$
would be a nonzero integer of absolute value less than $1$. Four estimates enter, each measured in units of
$K^3\log b$:
\begin{center}
\small
\begin{tabular}{lll}
\toprule
 & per $K^3\log b$ & \\
\midrule
real decay of $\Delta_K(\Xi_b)$ & $-2/9$ & Proposition~\ref{prop:decay}\\
$b$-adic content of the coefficients & $-5/6$ & Proposition~\ref{prop:badic}\\
cyclotomic denominators prime to $b$ & $+C$, $C\le1.0505756$ & Sections~\ref{sec:local}--\ref{sec:size}\\
nonvanishing & infinitely many $K$ & Proposition~\ref{prop:nonvan}\\
\midrule
total & $\le-0.00498$ & \\
\bottomrule
\end{tabular}
\end{center}
For a quadratic unit $\eta$ the corresponding row ``content'' is the real decay at the Galois conjugate, which is
$-1$ in units of $K^3\log\eta$, and the denominator bound of \cite{KriL} suffices with room to spare (its proved
constant is $1.1954$ for $Q=1$; the sharper evaluation sketched in \cite[Remark~4.7]{KriL} gives $1.1008$). Here the $b$-adic places see only the coefficients of $\Delta_K(X)$ one at a time, because the real
number $\Xi_b$ and the $b$-adic sum of the same series are unrelated. An entrywise $p$-adic count with a convexity
argument recovers five sixths (Section~\ref{sec:badic}); the loss comes from the half-integer weight
$t^{3N}=w^{3N/2}$ in the definition of $\Xi_b$. With the old local bounds, evaluated as in \cite[Remark~4.7]{KriL}, the total would be $+0.045$.

The second new ingredient is a sharper bound for the cyclotomic denominators. At a root of unity $\zeta$ we expand in
the coordinate $s=\omega e^{z\xi}$, $z=d\log(\tau/\zeta)$, in which the poles of a cluster become equally spaced points
(Section~\ref{sec:local}). The Hankel functional then loses at most two orders of weighted vanishing
(Lemma~\ref{lem:V}), and an elementary choice of weights gives two caps on the old bounds
(Theorem~\ref{prop:bound}): $3K$ at pure W-roots, and a cluster bound with every weight at least $\tfrac12$ at the
roots that are also poles of the moments. The resulting constant is $C=1.0505754\ldots$; numerically, the bound is attained at
almost every root of unity (Remark~\ref{rem:sharp}).

\subsection*{Organisation}
Section~\ref{sec:setup} recalls the construction and the results of \cite{KriL} that carry over to a rational point
without change. Section~\ref{sec:badic} proves the $b$-adic content bound, Sections~\ref{sec:local}
and~\ref{sec:bound} the denominator bound, and Section~\ref{sec:size} computes the constant~$C$.
Section~\ref{sec:proof} assembles the proof, Section~\ref{sec:remarks} contains numerical data and remarks, and
Section~\ref{sec:lean} describes the formal verification in Lean.

\section{The construction}\label{sec:setup}

Throughout, $b\ge2$ is an integer, $t=1/b$, and $K\ge2$. We use the construction of \cite[Section~2]{KriL} with
$Q=1$; the reference states it for the inverse $t$ of a quadratic unit, but every definition below makes sense for real
$0<t<1$. Put
\begin{gather*}
\rho=t,\qquad w=t^2,\qquad \alpha_k=\rho w^k=t^{2k+1},\\
\psi_N=\frac{t^{3N}}{(1-w^N)^3},\qquad S_a=\sum_{N=1}^a\psi_N,
\end{gather*}
$\theta=s\,\frac{d}{ds}$, and let $h_m$ be the complete homogeneous symmetric polynomial of degree $m$ ($h_m=0$ for
$m<0$). Then $\psi_N=b^{3N}/(b^{2N}-1)^3$ and $\Xi_b=\sum_N\psi_N$; and since
$U_n(b+b^{-1})=t^{-n}(1-w^n)/(b-b^{-1})$, $U_n(b+b^{-1})^{-3}=(b-b^{-1})^3\psi_n$.

For $g$ analytic on a neighbourhood of $|s|\le t^2$ put $L(g)=\sum_{n\ge1}\rho^n[\theta(\theta+1)g](w^n)$.

\begin{lemma}[{\cite[Lemma~2.3]{KriL}}]\label{lem:moments}
\textup{(i)} $L(s^k)=\nu_k:=k(k+1)\alpha_k/(1-\alpha_k)$ for $k\ge0$.
\textup{(ii)} For $a\ge1$, $L\bigl(1/(1-w^as)\bigr)=\lambda_a(\Xi_b-S_a)$ with $\lambda_a=2\rho^{-a}$.
\end{lemma}

Let $D_K(s)=\prod_{a=1}^K(1-w^as)$. For a polynomial $P_0$ of degree $<2K-1$ write
$P_0/D_K=Q_0+\sum_{a=1}^K\Res_a(P_0)/(1-w^as)$ with a polynomial $Q_0$. Let $L_X$ be the linear map with
$L_X(s^k)=\nu_k$ and $L_X(1/(1-w^as))=\lambda_a(X-S_a)$, $X$ an indeterminate, and
\[
\Delta_K(X)=\det\bigl[L_X(s^{i+j}/D_K)\bigr]_{0\le i,j<K}\in\QQ[X],\qquad \deg\Delta_K\le K .
\]
By Lemma~\ref{lem:moments}, $\Delta_K(\Xi_b)=\det[L(s^{i+j}/D_K)]$.

\subsection*{The formal parameter}
Every quantity above is the value at $\tau=t$ of a rational function of an indeterminate $\tau$ with rational
coefficients: $\rho=\tau$, $w=\tau^2$, $\alpha_k=\tau^{2k+1}$, $\lambda_a=2\tau^{-a}$,
$\psi_N=\tau^{3N}/(1-\tau^{2N})^3$. Let $\Delta_{K,\tau}(X)\in\QQ(\tau)[X]$ be the resulting polynomial; it is the
polynomial of \cite{KriL} for $Q=1$, and $\Delta_K(X)$ is its value at $\tau=1/b$. For a root of unity $\zeta$ we write
$e(\zeta)$ for the order of $w(\zeta)=\zeta^2$; if $\zeta$ has order $d$, then $e=d$ for $d$ odd and $e=d/2$ for $d$
even. We have $\alpha_k(\zeta)=1$ iff $d\mid 2k+1$; so this happens only for odd $d$, and then the least such
$k\ge1$ is $k_{\min}(d)=(d-1)/2$ for $d\ge3$ and $k_{\min}(1)=1$.

\begin{lemma}[{\cite[Lemma~4.1]{KriL}}]\label{lem:ring}
The coefficients of $\Delta_{K,\tau}(X)$ lie in $\ZZ[\tau,\tau^{-1},\Phi_d(\tau)^{-1}:d\ge1]$. No rational constant is
inverted.
\end{lemma}

The next two results are stated in \cite{KriL} for the inverse of a quadratic unit, but their proofs use only the
properties listed.

\begin{proposition}[{\cite[Proposition~3.1]{KriL}}]\label{prop:decay}
$\log|\Delta_K(\Xi_b)|\le-\tfrac29(K^3+3K^2-4)\log b+O(K^2)$, with an absolute implied constant.
\end{proposition}
\begin{proof}
The proof in \cite{KriL} uses only $0<t\le(\sqrt5-1)/2$, $|\rho|=t\le1$ and $|w|=t^2$, and gives the bound
$-\frac29(K^3+3K^2-4)\log(1/t)+O(K^2)$. Here $t=1/b\le\frac12$.
\end{proof}

\begin{proposition}[{\cite[Proposition~6.1]{KriL}}]\label{prop:nonvan}
$\Delta_K(\Xi_b)\ne0$ for infinitely many $K$.
\end{proposition}
\begin{proof}
The proof in \cite{KriL} uses only $0<|w|<1$, $\rho\ne0$ and that the nodes $w^n$ are distinct.
\end{proof}

\subsection*{Cluster bounds of \cite{KriL}}
Fix a root of unity $\zeta$ of order $d$ with $e=e(\zeta)\le K$, and partition $\{1,\dots,K\}$ into the clusters
$I_r=\{a\equiv r\bmod e\}$, $1\le r\le e$, of sizes $m_r$; the class $r=e$ consists of the multiples of $e$. Put
\begin{gather*}
c(m)=\sum_{j=0}^{m-2}\max(0,m+2-2j),\qquad c'(m)=\sum_{j=0}^{m-1}\max(0,m+2-2j),\\
W_\zeta=\sum_{r=1}^{e-1}c(m_r)+c'(m_e).
\end{gather*}
Let $v_\zeta$ be the order of vanishing at $\tau=\zeta$, extended to $\QQ(\zeta)((\tau-\zeta))[X]$ as the Gauss
valuation (the minimum over the coefficients), and $\rho_d=\max(0,K-1-k_{\min}(d))$ for odd $d$.

\begin{proposition}[{\cite[Proposition~4.2 and Lemma~4.3]{KriL}}]\label{prop:old}
\textup{(i)} If $d$ is even and $e\le K$, then $-v_\zeta(\Delta_{K,\tau})\le W_\zeta$.
\textup{(ii)} If $d$ is odd and $e\le K$, then $-v_\zeta(\Delta_{K,\tau})\le W_\zeta+\rho_d$.
\textup{(iii)} If $d$ is odd and $d>K$, then $-v_\zeta(\Delta_{K,\tau})\le\rho_d$.
\textup{(iv)} If $d$ is even and $e>K$, then $\Delta_{K,\tau}$ is regular at $\zeta$.
\end{proposition}
\begin{proof}
These are statements about the rational function $\Delta_{K,\tau}$, which is the same as in \cite{KriL} for $Q=1$.
(i)--(iii) are \cite[Proposition~4.2]{KriL} (its extra term $\delta_\alpha\max(0,K-1-k_{\min})$ is absent for even $d$, which are not $\alpha$-roots) and \cite[Lemma~4.3]{KriL}; for $d=1$,
(ii) reads $-v\le c'(K)+K-2$. For (iv), $\zeta$ is neither a W-root nor an $\alpha$-root, so it is not a pole of any
coefficient by Lemma~\ref{lem:ring} and the list of $\cD_K$ in \cite[Lemma~4.1]{KriL}.
\end{proof}

We use the facts (a)--(d) of \cite[Section~4.1]{KriL}: with $\varpi=\tau-\zeta$ and the poles $r_a=w^{-a}$ of $1/D_K$,
(a) $v(r_a-r_c)=1$ if $e\mid a-c\ne0$ and $=0$ otherwise; (b) $S_a$ has a pole of order $\le3$ at $\zeta$, and is regular
if $a<e$; (c) $1-\alpha_k$ has at most a simple zero at $\zeta$; (d) $\lambda_a$ and $r_a$ are units.
Following \cite{KriL}, $\zeta$ is a \emph{W-root} if $e(\zeta)\le K$ and an \emph{$\alpha$-root} if $\alpha_k(\zeta)=1$ for some
$1\le k\le K-2$; a \emph{pure W-root} is a W-root that is not an $\alpha$-root. For $Q=1$ the pure W-roots are the roots
of even order $d\le2K$.

\section{The $b$-adic content}\label{sec:badic}

Put $G(K)=K^2(K+1)-\tfrac16K(K+1)(K+2)=\tfrac56K^3+\tfrac12K^2-\tfrac13K$.

\begin{proposition}\label{prop:badic}
Let $c$ be a coefficient of $\Delta_K(X)=\Delta_{K,1/b}(X)$ and $p$ a prime dividing $b$. Then
$v_p(c)\ge G(K)\,v_p(b)$.
\end{proposition}

Throughout the proof $\tau=1/b$, all quantities are rational numbers, $|\cdot|_p$ is the $p$-adic absolute value, and
$\varrho=|b|_p<1$. For a polynomial in $X$ we write $|\cdot|_p$ for the maximum over its coefficients.

\subsection*{The matrix}
Put $r_a=w^{-a}=b^{2a}$ for $1\le a\le K$ and $F(s)=\prod_{a=1}^K(s-r_a)$. Since $1-w^as=-w^a(s-r_a)$,
$D_K=(-1)^Kb^{-K(K+1)}F$, so the $(i,j)$ entry of the matrix defining $\Delta_K(X)$ is
\[
L_X(s^{i+j}/D_K)=(-1)^Kb^{K(K+1)}\,T_{i+j},\qquad T_k=L_X(s^k/F).
\]
For $k\le2K-2$,
\[
\frac{s^k}{F}=\sum_{j=0}^{k-K}h_{k-K-j}(r)\,s^j+\sum_{a=1}^K\frac{r_a^k}{F'(r_a)(s-r_a)},\qquad r=(r_1,\dots,r_K),
\]
and since $1/(s-r_a)=-w^a/(1-w^as)$ and $w^a\lambda_a=2\tau^a=2b^{-a}$,
\[
T_k=\sum_{j=0}^{k-K}h_{k-K-j}(r)\,\nu_j-2\sum_{a=1}^K\frac{r_a^k\,b^{-a}}{F'(r_a)}\,(X-S_a).
\]

\begin{lemma}\label{lem:sizes}
\textup{(i)} $|h_m(r)|_p\le1$, $|\nu_j|_p\le1$ and $|S_a|_p\le1$.
\textup{(ii)} $|F'(r_a)|_p=\varrho^{\,2aK-a^2-a}$.
\textup{(iii)} $|T_k|_p\le\varrho^{-(K-k)_+^2}$, where $y_+=\max(y,0)$.
\end{lemma}
\begin{proof}
(i) $h_m(r)$ is an integer. $\nu_j=j(j+1)/(b^{2j+1}-1)$ and $\psi_N=b^{3N}/(b^{2N}-1)^3$ have denominators prime to
$p$. (ii) $r_a-r_c=b^{2\min(a,c)}(\pm1\mp b^{2|a-c|})$, and the second factor is $\equiv\pm1\pmod p$; so
$|F'(r_a)|_p=\varrho^{N}$ with $N=\sum_{c<a}2c+\sum_{c>a}2a=2aK-a^2-a$. (iii) By (i), the polynomial part and each
$X-S_a$ have size $\le1$. The $a$-th pole term has size at most $\varrho^{2ak-a-(2aK-a^2-a)}=\varrho^{a(a-2(K-k))}$, and
$a(a-2(K-k))\ge-(K-k)_+^2$ for every integer $a\ge1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:badic}]
By Lemma~\ref{lem:sizes}, both coefficients of the $(i,j)$ entry $L_X(s^{i+j}/D_K)$ have size at most
$\varrho^{\,K(K+1)-(K-i-j)_+^2}$. For real $x,y$, $2\bigl(\tfrac{x+y}2\bigr)_+^2\le x_+^2+y_+^2$; with $x=K-2i$ and
$y=K-2j$ this gives
\[
(K-i-j)_+^2\le\tfrac12\bigl((K-2i)_+^2+(K-2j)_+^2\bigr).
\]
Every term of the Leibniz expansion of the determinant is a product of $K$ entries $(i,\sigma(i))$. Its
coefficients therefore have size at most $\varrho^E$, with
\begin{align*}
E&=\sum_i\Bigl(K(K+1)-(K-i-\sigma(i))_+^2\Bigr)\ge K^2(K+1)-\sum_{i=0}^{K-1}(K-2i)_+^2\\
&=K^2(K+1)-\tfrac16K(K+1)(K+2)=G(K),
\end{align*}
since $\sum_{i<K}(K-2i)_+^2$ is the sum of the squares of the integers in $[0,K]$ of the parity of $K$. The
ultrametric inequality gives $|c|_p\le\varrho^{G(K)}$, i.e.\ $v_p(c)\ge G(K)v_p(b)$.
\end{proof}

\begin{remark}\label{rem:badic}
The bound is close to the truth for the leading coefficient but not in the middle. Writing $\det[T_{i+j}]$ as a
polynomial in $Y=X-\widehat\Xi$, where $\widehat\Xi=\sum_N\psi_N$ is the formal series in $x=1/\tau$, and expanding by
Cauchy--Binet, one finds the same bound $G(K)$ for the $Y^j$-coefficient, attained at $j=K$. For odd $b$ the bound of
Proposition~\ref{prop:badic} is attained in several cases (e.g.\ $b=3$, $K=4,6,7$). For $b=2$ the true $2$-adic content
of $\Delta_K(X)$ is larger: $0.8635\,K^3$ at $K=48$ against $G(48)/48^3=0.8436$, and an extrapolation suggests about
$0.856\,K^3$ in the limit [heuristic]. The excess comes from the coefficients with $j\approx K/2$, where the complementary
minors in the Cauchy--Binet expansion have positive order. We do not need it.
\end{remark}

\section{Local analysis at a root of unity}\label{sec:local}

Fix a primitive $d$-th root of unity $\zeta$, $d\ge2$, and let $e=e(\zeta)$. Put $\varpi=\tau-\zeta$,
$\cK=\QQ(\zeta)((\varpi))$, $\cO=\QQ(\zeta)[[\varpi]]$ and $v=\ord_\varpi$. Let
\[
z=d\log(\tau/\zeta)=d\log(1+\varpi/\zeta)\in\varpi\cO,\qquad v(z)=1,
\]
so that $\tau=\zeta e^{z/d}$. For $a\in\ZZ$ the node $r_a=\tau^{-2a}$ equals $\omega_ae^{z\kappa_a}$ with
$\omega_a=\zeta^{-2a}$ and $\kappa_a=-2a/d$. Two nodes have the same $\omega$ iff $a\equiv a'\pmod e$; the possible
values of $\omega_a$ form the set $\Omega$ of $e$-th roots of unity, the \emph{cluster points}.

\subsection{Weighted order}
Let $\xi$ be a new indeterminate. For $\omega\in\Omega$ let $\cK[s]_{\mathrm{loc}}$ be the ring obtained from $\cK[s]$ by
inverting the elements $s-r_a$, $a\ne0$. The substitution $s\mapsto\omega e^{z\xi}$ is a ring homomorphism
$\cK[s]_{\mathrm{loc}}\to\cK[[\xi]]$: if $\omega_a\ne\omega$, then $\omega e^{z\xi}-r_a$ has the unit constant term
$\omega-\omega_a+O(\varpi)$; if $\omega_a=\omega$, then
\begin{equation}\label{eq:node}
\omega e^{z\xi}-r_a=\omega e^{z\kappa_a}\,z(\xi-\kappa_a)\,u_a,\qquad u_a=\sum_{i\ge0}\frac{(z(\xi-\kappa_a))^i}{(i+1)!},
\end{equation}
where $u_a$ is a unit of $\cO[[\xi]]$, and $\xi-\kappa_a$ is invertible in $\QQ[[\xi]]$ because $\kappa_a\ne0$. For
$g\in\cK[s]_{\mathrm{loc}}$ let $\wt_\omega(g)$ be the largest $n\in\ZZ\cup\{\infty\}$ with
$g(\omega e^{z\xi})\in\varpi^n\cO[[\xi]]$ (if there is one).

\begin{lemma}\label{lem:wt}
\textup{(W1)} $\wt_\omega(gh)\ge\wt_\omega(g)+\wt_\omega(h)$ and $\wt_\omega(\theta g)\ge\wt_\omega(g)-1$.
\textup{(W2)} $\wt_\omega(s-r_a)\ge1$ and $\wt_\omega((s-r_a)^{-1})\ge-1$ if $\omega_a=\omega$; both are $\ge0$ if
$\omega_a\ne\omega$. \textup{(W3)} For a constant $c\in\cK$, $\wt_\omega(c)=v(c)$.
\end{lemma}
\begin{proof}
(W1): the substitution is multiplicative, and
$\frac{d}{d\xi}g(\omega e^{z\xi})=z\,(\theta g)(\omega e^{z\xi})$, while $\frac d{d\xi}$ preserves
$\varpi^n\cO[[\xi]]$. (W2) is \eqref{eq:node}, and (W3) is clear.
\end{proof}

\subsection{The functional}
For a polynomial $q=\sum_kq_ks^k\in\cK[s]$ put $L(q)=\sum_kq_k\nu_k$, with $\nu_k$ expanded in $\cK$.

\begin{lemma}\label{lem:V}
Let $q\in\cK[s]$ and $n\le\min_{\omega\in\Omega}\wt_\omega(q)$.
\begin{itemize}
\item[(a)] If $d$ is even, then $v(L(q))\ge n-2$.
\item[(b)] If $d$ is odd, then $L(q)=L_{\mathrm{loc}}(q)+z^{-1}J(q)$ with $v(L_{\mathrm{loc}}(q))\ge n-2$ and
\[
J(q)=-d\sum_{k:\ d\mid 2k+1}\frac{k(k+1)}{2k+1}\,q_k .
\]
\item[(c)] If $q\in\cO[s]$, then $v(L(q))\ge0$ for $d$ even; for $d$ odd, $v(L_{\mathrm{loc}}(q))\ge0$,
$v(J(q))\ge0$, and $J(q)=0$ if $\deg q<(d-1)/2$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $\mathfrak h=\theta(\theta+1)q=\sum_kk(k+1)q_ks^k$ and $f(y)=y\,\mathfrak h(y^2)=\sum_kk(k+1)q_ky^{2k+1}$. With
$\ell(u)=u/(1-u)$ we have $L(q)=\sum_kk(k+1)q_k\ell(\tau^{2k+1})=\sum_{n'}f_{n'}\ell(\tau^{n'})$, the sum over odd $n'$. Group
the exponents by $N\equiv n'\pmod d$ and put
\[
R_N(x)=\sum_{n'\equiv N}f_{n'}e^{n'x}=\frac1d\sum_{\sigma\bmod d}\zeta^{-\sigma N}f(\zeta^\sigma e^x).
\]
Since $\tau^{n'}=\zeta^Ne^{n'z/d}$:

If $\zeta^N\ne1$, then $\ell(\zeta^Ne^y)=\sum_{i\ge0}A_{N,i}y^i/i!$ with $A_{N,i}\in\QQ(\zeta)$, and
\[
\sum_{n'\equiv N}f_{n'}\ell(\tau^{n'})=\sum_{i\ge0}\frac{A_{N,i}}{i!\,d^i}\,z^i\,R_N^{(i)}(0),
\]
a convergent series in $\cK$.

If $\zeta^N=1$, i.e.\ $d\mid n'$, which forces $d$ odd, then
$\ell(e^y)=-y^{-1}-\tfrac12-\sum_{i\ge1}B_{2i}y^{2i-1}/(2i)!$, and the term $-y^{-1}$ contributes
$-\frac dz\sum_{d\mid n'}f_{n'}/n'=z^{-1}J(q)$; the remaining terms are of the same form as above.

It remains to bound $v(z^iR_N^{(i)}(0))$. We have $f(\zeta^\sigma e^x)=\zeta^\sigma e^x\,\mathfrak h(\zeta^{2\sigma}e^{2x})$, and
$\zeta^{2\sigma}\in\Omega$. Substituting $x=z\xi/2$ and using (W1) twice,
$\mathfrak h(\zeta^{2\sigma}e^{z\xi})\in\varpi^{n-2}\cO[[\xi]]$; also $e^{z\xi/2}\in\cO[[\xi]]$. So
$R_N(z\xi/2)=\sum_iR_N^{(i)}(0)z^i\xi^i/(2^ii!)\in\varpi^{n-2}\cO[[\xi]]$, i.e.\ $v(z^iR_N^{(i)}(0))\ge n-2$ for all
$i$. This proves (a) and (b).

(c) If $d\nmid2k+1$, then $1-\tau^{2k+1}$ is a unit of $\cO$ and $\nu_k\in\cO$. If $d\mid2k+1$, then
$\nu_k=k(k+1)\ell(e^{(2k+1)z/d})=-\frac{d\,k(k+1)}{(2k+1)z}+(\text{element of }\cO)$. So $L(q)-z^{-1}J(q)\in\cO$ and
$J(q)\in\cO$ for $q\in\cO[s]$. The least $k$ with $d\mid2k+1$ is $(d-1)/2$.
\end{proof}

\subsection{Entries}
Let $F(s)=\prod_{a=1}^K(s-r_a)$ as in Section~\ref{sec:badic}; then $D_K=(-1)^K\tau^{K(K+1)}F$, and $\tau$ is a unit of
$\cO$. We call $\varphi_0,\dots,\varphi_{K-1}$ an \emph{admissible basis} if $\varphi_i=\prod_{a\in Z_i}(s-r_a)$ for subsets
$Z_i\subseteq\{1,\dots,K\}$, $\deg \varphi_i<K$, and the transition matrix from $1,s,\dots,s^{K-1}$ to $(\varphi_i)$ lies in
$\mathrm{GL}_K(\cO)$. Then
\[
v_\zeta(\Delta_{K,\tau})=v\bigl(\det[H_{ij}]\bigr),\qquad H_{ij}=L_X(\varphi_i\varphi_j/F).
\]
Two examples: the \emph{round-robin basis} $Z_i=\{1,\dots,i\}$ (monic and graded, so unitriangular over $\cO$), and the
\emph{cluster basis} of \cite[Proposition~4.2]{KriL}, $N_{r,j}=(F/F_r)\prod(\text{top }j\text{ nodes of }I_r)$,
$0\le j<m_r$, where $F_r=\prod_{a\in I_r}(s-r_a)$; its transition matrix has unit determinant by the Chinese remainder
argument given there.

For $1\le\varrho\le e$ write $n_\varrho(i)=\#\{a\in Z_i:a\equiv\varrho\bmod e\}$ and
$m_\varrho=\#\{1\le a\le K:a\equiv\varrho\bmod e\}$, and put
\[
\Lambda_{ij}=\min_\varrho\bigl(n_\varrho(i)+n_\varrho(j)-m_\varrho\bigr)-2 .
\]

\begin{lemma}\label{lem:E}
Write $\varphi_i\varphi_j/F=q_{ij}+\sum_aR_a/(s-r_a)$ with $q_{ij}\in\cO[s]$ and $R_a=(\varphi_i\varphi_j)(r_a)/F'(r_a)$. Then
$H_{ij}=L(q_{ij})+\sum_aR_a\mu_a$ with $\mu_a=L_X(1/(s-r_a))=-w^a\lambda_a(X-S_a)$, and:
\begin{enumerate}
\item $R_a=0$ if $a\in Z_i\cup Z_j$; otherwise $v(R_a\mu_a)\ge n_\varrho(i)+n_\varrho(j)-(m_\varrho-1)-3\,[a\ge e]$, where
$\varrho\equiv a\bmod e$.
\item $\wt_\omega(q_{ij})\ge\Lambda_{ij}+2$ for every $\omega\in\Omega$.
\item $v(L_{\mathrm{loc}}(q_{ij}))\ge\max(0,\Lambda_{ij})$, where $L_{\mathrm{loc}}=L$ for $d$ even; for $d$ odd,
$v(z^{-1}J(q_{ij}))\ge-1$, and $J(q_{ij})=0$ unless $\deg \varphi_i+\deg \varphi_j-K\ge(d-1)/2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $\varphi_i(r_a)=\prod_{c\in Z_i}(r_a-r_c)$ has valuation $n_\varrho(i)$ if $a\notin Z_i$, by fact (a); $F'(r_a)$ has
valuation $m_\varrho-1$; $w^a\lambda_a=2\tau^a$ is a unit; and $X-S_a$ has Gauss valuation $\ge-3$, and $\ge0$ if
$a<e$, by fact (b).

(2) Fix $\omega=\omega_\varrho$. By (W1), (W2), $\wt_\omega(\varphi_i\varphi_j/F)\ge n_\varrho(i)+n_\varrho(j)-m_\varrho$. For a node
$a$ of the same cluster, $\wt_\omega(R_a/(s-r_a))\ge v(R_a)-1\ge n_\varrho(i)+n_\varrho(j)-m_\varrho$ by (1) and (W3).
For a node $a$ of another cluster $\varrho'$, $\wt_\omega(R_a/(s-r_a))\ge v(R_a)\ge
n_{\varrho'}(i)+n_{\varrho'}(j)-m_{\varrho'}+1$. Hence $\wt_\omega(q_{ij})\ge\min_{\varrho'}(n_{\varrho'}(i)+
n_{\varrho'}(j)-m_{\varrho'})=\Lambda_{ij}+2$.

(3) The quotient $q_{ij}$ of $\varphi_i\varphi_j\in\cO[s]$ by the monic $F\in\cO[s]$ lies in $\cO[s]$ and has degree
$\deg \varphi_i+\deg \varphi_j-K$. Apply Lemma~\ref{lem:V} with $n=\Lambda_{ij}+2$.
\end{proof}

Let $E_{ij}$ be the minimum of the lower bounds in Lemma~\ref{lem:E} over the terms that are present: $\max(0,\Lambda_{ij})$
if $\deg \varphi_i+\deg \varphi_j\ge K+1$ (for smaller degree $q_{ij}$ is a constant and $L(q_{ij})=q_{ij}\nu_0=0$), the bound $-1$
if $d$ is odd and $\deg \varphi_i+\deg \varphi_j-K\ge(d-1)/2$, and the bound of (1) for each $a\notin Z_i\cup Z_j$. Then
$v(H_{ij})\ge E_{ij}$.

\begin{theorem}\label{thm:local}
Let $(\varphi_i)$ be an admissible basis and $u_0,\dots,u_{K-1}$ real numbers with $u_i+u_j\le E_{ij}$ for all $i,j$. Then
$-v_\zeta(\Delta_{K,\tau})\le-2\sum_iu_i$.
\end{theorem}
\begin{proof}
Each term $\pm\prod_iH_{i,\sigma(i)}$ of the Leibniz expansion of $\det[H_{ij}]$ has valuation
$\ge\sum_iE_{i,\sigma(i)}\ge\sum_i(u_i+u_{\sigma(i)})=2\sum_iu_i$.
\end{proof}

\section{The denominator bound}\label{sec:bound}

Put
\[
\tilde c(m)=1+\sum_{j=0}^{m-2}\max(1,m+2-2j),\qquad \tilde c'(m)=\sum_{j=0}^{m-1}\max(1,m+2-2j),
\]
and, for a root of unity $\zeta$ of odd order $d\le K$ (so $e=d$), $B_\zeta=\sum_{r=1}^{d-1}\tilde c(m_r)+\tilde c'(m_d)$.
Thus $\tilde c$, $\tilde c'$ are $c$, $c'$ with every summand raised to at least $1$ (and one extra $1$ for $\tilde c$).

\begin{theorem}\label{prop:bound}
Let $\zeta$ be a root of unity of order $d$ and $e=e(\zeta)$. Then $-v_\zeta(\Delta_{K,\tau})\le b_{K,d}$, where
\begin{itemize}
\item $b_{K,1}=c'(K)+K-2$;
\item for even $d$: $b_{K,d}=\min(W_\zeta,3K)$ if $e\le K$, and $b_{K,d}=0$ if $e>K$;
\item for odd $d\ge3$: $b_{K,d}=\min(W_\zeta+\rho_d,B_\zeta)$ if $d\le K$, and $b_{K,d}=\rho_d$ if $d>K$.
\end{itemize}
\end{theorem}

\begin{proof}
The bounds $c'(K)+K-2$, $W_\zeta$, $W_\zeta+\rho_d$, $\rho_d$ and $0$ are Proposition~\ref{prop:old}. It remains to prove
$3K$ for even $d$ with $e\le K$, and $B_\zeta$ for odd $d$ with $3\le d\le K$. Both follow from
Theorem~\ref{thm:local}.

\emph{The bound $3K$ ($d$ even).} Take the round-robin basis $Z_i=\{1,\dots,i\}$. There is no $J$-term, a pole term has
valuation $\ge n_\varrho(i)+n_\varrho(j)-m_\varrho-2\ge\Lambda_{ij}$, and the polynomial term has valuation
$\ge\max(0,\Lambda_{ij})\ge\Lambda_{ij}$; so $E_{ij}\ge\Lambda_{ij}$. Put
$u_i=\min_\varrho\bigl(n_\varrho(i)-\tfrac12m_\varrho\bigr)-1$. A sum of minima is at most the minimum of the sums, so
$u_i+u_j\le\Lambda_{ij}\le E_{ij}$. Write $K=qe+s_0$ and $i=pe+c$ with $0\le s_0,c<e$. For $1\le\varrho\le e$,
$n_\varrho(i)=p+[\varrho\le c]$ and $m_\varrho=q+[\varrho\le s_0]$, so
\[
\min_\varrho\bigl(n_\varrho(i)-\tfrac12m_\varrho\bigr)=p-\tfrac q2-\tfrac12[c<s_0]
\]
(take $c<\varrho\le s_0$ if $c<s_0$, and $\varrho=e$ otherwise). Summing over $0\le i<K$, that is over $p<q$ with all $c$
and over $p=q$ with $c<s_0$:
\[
\sum_{i<K}\Bigl(p-\frac q2-\frac{[c<s_0]}2\Bigr)=\frac{eq(q-1)}2+qs_0-\frac{qK}2-\frac{(q+1)s_0}2=-\frac K2 .
\]
Hence $-2\sum_iu_i=K+2K=3K$.

\emph{The bound $B_\zeta$ ($d$ odd, $3\le d\le K$).} Take the cluster basis $N_{r,j}$, $1\le r\le d$, $0\le j<m_r$. Its
element $N_{r,j}$ has $n_r=j$ zeros in the cluster $I_r$ and all $m_{r'}$ zeros in every other cluster. Write $m=m_r$
and $I_r=\{a_1<\dots<a_m\}$; for $r<d$ the node $a_1=r<e$ is regular and the others are singular (fact (b)); for $r=d$
all nodes are singular. By Lemma~\ref{lem:E}:
\begin{itemize}
\item for $N_{r,j}$, $N_{r',k}$ with $r\ne r'$: $F$ divides the product, so there are no pole terms, and
$E\ge\min(0,-1)=-1$;
\item for $N_{r,j}$, $N_{r,k}$: the pole terms sit at the nodes $a_i$ with $i\le m-\max(j,k)$ and have valuation
$\ge j+k-(m-1)-3[a_i\ \text{singular}]$; the polynomial term is $\ge0$ and the $J$-term $\ge-1$.
\end{itemize}
Put $u_{r,j}=-\max\bigl(\tfrac12,\tfrac{m+2}2-j\bigr)$, except $u_{r,m-1}=-\frac12$ if $r<d$. All weights are
$\le-\frac12$, which settles different clusters. In a cluster, if $r=d$ or $\max(j,k)\le m-2$, then
$E\ge\min(-1,j+k-m-2)$, and $u_{r,j}+u_{r,k}\le\min(-1,j+k-m-2)$ because $u_{r,j}\le j-\frac{m+2}2$ for these
indices. If $r<d$ and $k=m-1$, the only pole term is at the regular node $a_1$, of valuation $\ge j\ge0$; so $E\ge-1$,
while $u_{r,j}+u_{r,m-1}\le-1$. By Theorem~\ref{thm:local}, $-v\le-2\sum u_{r,j}$, and
$-2\sum_ju_{r,j}=\sum_{j=0}^{m-1}\max(1,m+2-2j)=\tilde c'(m)$ for $r=d$, and
$\sum_{j=0}^{m-2}\max(1,m+2-2j)+1=\tilde c(m)$ for $r<d$. The total is $B_\zeta$.
\end{proof}

\begin{remark}\label{rem:compare}
For $d$ even the cap $3K$ improves $W_\zeta$ exactly when $e<K/4$, up to $O(1)$: by Lemma~\ref{lem:chord} below,
$W_\zeta=Kg(e/K)+O(1)$, and $g(x)=4-4x\le3$ on $[\frac14,1]$ while $g>3$ on $(0,\frac14)$. For odd $d$, since
$\tilde c(m)-c(m)=\lfloor(m-2)/2\rfloor$ for $m\ge4$, one has $B_\zeta=W_\zeta+\frac K2+O(d)$, against
$W_\zeta+\rho_d=W_\zeta+K-\frac{d+1}2$. In the limit these two caps lower the constant for $Q=1$ from $1.1008$, the
evaluation of the old local bounds sketched in \cite[Remark~4.7]{KriL}, to $1.0506$ (Section~\ref{sec:size}).
\end{remark}

\begin{corollary}\label{cor:global}
Let $C_K(\tau)=\prod_{d\ge1}\Phi_d(\tau)^{b_{K,d}}$. Then $C_K(\tau)\Delta_{K,\tau}(X)\in\ZZ[\tau^{\pm1}][X]$.
\end{corollary}
\begin{proof}
As in \cite[Proposition~4.4]{KriL}. By Lemma~\ref{lem:ring} a coefficient is $P_1/(\tau^n\prod_d\Phi_d^{n_d})$
with $P_1\in\ZZ[\tau]$. The bound $v_\zeta\ge-b_{K,d}$ at every primitive $d$-th root of unity forces
$\Phi_d^{n_d-b_{K,d}}\mid P_1$ in $\QQ[\tau]$ when $n_d>b_{K,d}$, hence in $\ZZ[\tau]$, as $\Phi_d$ is monic. Only
finitely many $b_{K,d}$ are nonzero: $b_{K,d}=0$ for $d>2K$.
\end{proof}

\section{The size of the denominator}\label{sec:size}

Let $g,\tilde g\colon(0,1]\to\RR$ be the functions that are linear on each interval $[\frac1{m+1},\frac1m]$ and take
the values $g(\frac1m)=c(m)/m$ and $\tilde g(\frac1m)=\tilde c(m)/m$ ($m\ge1$).

\begin{lemma}\label{lem:chord}
Let $1\le e\le K$ and write $K=qe+s_0$ with $0\le s_0<e$. Then
\[
W_\zeta=Kg(e/K)+\delta\quad(0\le\delta\le3),
\]
and, if $d=e$ is odd, $B_\zeta=K\tilde g(d/K)+\tilde\delta$ with $0\le\tilde\delta\le2$.
\end{lemma}
\begin{proof}
The classes $r=1,\dots,s_0$ have $q+1$ elements and the others, including $r=e$, have $q$. So
$\sum_{r\le e}c(m_r)=s_0\,c(q+1)+(e-s_0)\,c(q)$. With $x=e/K\in(\frac1{q+1},\frac1q]$,
$Kg(x)=K\bigl[(1-qx)c(q+1)+((q+1)x-1)c(q)\bigr]=s_0\,c(q+1)+(e-s_0)c(q)$. Finally $\delta=c'(q)-c(q)=\max(0,4-q)$. The
same computation gives $B_\zeta$, with $\tilde\delta=\tilde c'(q)-\tilde c(q)=\max(1,4-q)-1$.
\end{proof}

\begin{lemma}\label{lem:gprops}
\textup{(i)} $c(m)\le(m+3)^2/4$ for all $m\ge1$, with $c(m)=\lfloor(m+3)^2/4\rfloor$ for $m\ge4$; and
$\tilde c(m)=c(m)+\lfloor(m-2)/2\rfloor$ for $m\ge4$, $\tilde c(m)=c(m)+1$ for $m\le3$. In particular
$\tilde c(m)\le c(m)+m$, and $\tilde g\le g+1$ on $(0,1]$.
\textup{(ii)} $g$ and $\tilde g$ are continuous, and there is an absolute constant $A_1$ with $0\le g(x),\tilde g(x)\le
A_1/x$ and with total variation of $g$ and of $\tilde g$ on $[x,1]$ at most $A_1/x$.
\textup{(iii)} $\min(g,3)=3$ on $(0,\frac14]$ and $g(x)=4-4x$ on $[\frac14,1]$.
\end{lemma}
\begin{proof}
(i) The summands $\max(0,m+2-2j)$ are positive exactly for $j\le\lceil m/2\rceil$, and $\lceil m/2\rceil\le m-2$ for
$m\ge4$. So for $m\ge4$, $c(m)$ is the sum of the positive integers $\le m+2$ of the parity of $m$, which is
$(m+2)(m+4)/4$ for even $m$ and $(m+3)^2/4$ for odd $m$, i.e.\ $\lfloor(m+3)^2/4\rfloor$; and $c(1),c(2),c(3)=0,4,8$.
For $\tilde c$: a summand $\max(1,m+2-2j)$ exceeds $\max(0,m+2-2j)$ by $1$ exactly when $j\ge(m+2)/2$; for $m\ge4$ there
are $m-1-\lceil(m+2)/2\rceil=\lfloor(m-2)/2\rfloor-1$ such $j\le m-2$, plus the extra $1$. The chord interpolation is
monotone in the node values, so $\tilde g\le g+1$.
(ii) Continuity is clear. By (i), for $m\ge4$ the slope of $g$ on $[\frac1{m+1},\frac1m]$ is
\begin{align*}
(m+1)c(m)-mc(m+1)&=\tfrac14\bigl((m+1)(m+3)^2-m(m+4)^2\bigr)+O(m)\\
&=-\tfrac14m(m+1)+O(m),
\end{align*}
which is $O(x^{-2})$; the same holds for $\tilde g$, whose node values differ from those of $g$ by $O(1)$. The node values
are $O(m)=O(1/x)$. Integrating the slope bound gives the variation bound.
(iii) The node values $c(1)=0$, $c(2)/2=2$, $c(3)/3=8/3$, $c(4)/4=3$ lie on the line $4-4x$, and $c(m)/m\ge3$ for
$m\ge4$ by (i).
\end{proof}

\begin{lemma}\label{lem:totient}
For $y\ge2$,
\begin{gather*}
\sum_{\substack{n\le y\\ n\ \mathrm{odd}}}\eu(n)=\frac2{\pi^2}y^2+O(y\log y),\\
\sum_{n\le y}\eu(2n)=\frac4{\pi^2}y^2+O(y\log y).
\end{gather*}
\end{lemma}
\begin{proof}
From $\eu(n)=\sum_{ab=n}\mu(a)b$, and since the divisors of an odd number are odd,
\begin{align*}
\sum_{\substack{n\le y\\ n\ \mathrm{odd}}}\eu(n)&=\sum_{\substack{a\le y\\ a\ \mathrm{odd}}}\mu(a)\sum_{\substack{c\le y/a\\
c\ \mathrm{odd}}}c=\sum_{\substack{a\le y\\ a\ \mathrm{odd}}}\mu(a)\Bigl(\frac{y^2}{4a^2}+O\Bigl(\frac ya\Bigr)\Bigr)\\
&=\frac{y^2}4\prod_{p>2}(1-p^{-2})+O(y\log y),
\end{align*}
and $\prod_{p>2}(1-p^{-2})=\frac6{\pi^2}\cdot\frac43=\frac8{\pi^2}$. For the second sum,
$\sum_{n\le y}\eu(2n)=\sum_{m\le2y}\eu(m)-\sum_{m\le2y,\ m\ \mathrm{odd}}\eu(m)$, and
$\sum_{m\le Y}\eu(m)=\frac3{\pi^2}Y^2+O(Y\log Y)$ \cite[Theorem~330]{HW}.
\end{proof}

\begin{lemma}\label{lem:partial}
Let $a(n)$ be an arithmetic function with $\sum_{n\le y}a(n)=\kappa y^2+E(y)$ and $|E(y)|\le A_0\,y\log(2+y)$ for
$y\ge1$. Let $X_0>0$ and let $\mathcal F\colon(0,X_0]\to\RR$ be continuous, with $|\mathcal F(x)|\le A_1/x$ and total
variation at most $A_1/x$ on $[x,X_0]$. Then for $K\ge2$
\[
\sum_{1\le n\le X_0K}a(n)\,\mathcal F(n/K)=2\kappa K^2\int_0^{X_0}\mathcal F(x)\,x\,dx+O(K\log^2K),
\]
the implied constant depending only on $\kappa$, $A_0$, $A_1$, $X_0$.
\end{lemma}
\begin{proof}
Let $\mathcal A(u)=\sum_{n\le u}a(n)$, $Y=X_0K$ and $f(u)=\mathcal F(u/K)$. Riemann--Stieltjes integration by parts on
$[1,Y]$ (with $\mathcal A(1^-)=0$), followed by a second integration by parts of the main term, gives
\[
\sum_{1\le n\le Y}a(n)f(n)=f(Y)E(Y)+\kappa f(1)+2\kappa\int_1^Yf(u)\,u\,du-\int_1^YE(u)\,df(u).
\]
Here $|f(Y)E(Y)|=O(K\log K)$ and $|f(1)|\le A_1K$. The integral equals
$2\kappa K^2\int_{1/K}^{X_0}\mathcal F(x)x\,dx$, and $\int_0^{1/K}|\mathcal F(x)|x\,dx\le A_1/K$. On a dyadic interval
$[U,2U]\subseteq[1,Y]$ we have $|E|\le2A_0U\log(2+2U)$, and the variation of $f$ there is at most $A_1K/U$; so this
interval contributes $O(K\log(2+U))$ to the last integral, and the $O(\log K)$ intervals contribute $O(K\log^2K)$.
\end{proof}

Put
\begin{gather*}
I_e=\int_0^1\min(g(x),3)\,x\,dx,\qquad I_o=\int_0^1\min\Bigl(g(x)+1-\frac x2,\ \tilde g(x)\Bigr)x\,dx,\\
C=\frac8{\pi^2}I_e+\frac4{\pi^2}\Bigl(I_o+\frac13\Bigr).
\end{gather*}

\begin{proposition}\label{prop:size}
\textup{(i)} $I_e=\frac{21}{32}$ and $I_o\le0.9463579$; hence $C\le1.0505756$. (Numerically $I_o=0.94635\ldots$ and
$C=1.0505754\ldots$.)
\textup{(ii)} $\log C_K(b)\le(C+o(1))\,K^3\log b$ as $K\to\infty$, where $C_K(b)=\prod_{d\ge1}\Phi_d(b)^{b_{K,d}}$
and the $o(1)$ is uniform in $b\ge2$.
\end{proposition}

\begin{proof}
(i) By Lemma~\ref{lem:gprops}(iii), $I_e=\int_0^{1/4}3x\,dx+\int_{1/4}^1(4-4x)x\,dx=\frac3{32}+\frac9{16}=\frac{21}{32}$.
For $I_o$: on each interval $[\frac1{m+1},\frac1m]$ the integrand is the minimum of two linear functions times $x$; we
integrated it exactly in rational arithmetic for $m\le3000$. On $(0,\frac1{3001}]$ the integrand is $\ge0$ and
$\le\tilde g(x)x\le\frac14+8x$. The last bound holds on $[\frac1{m+1},\frac1m]$ for $m\ge2$: the chord is at most the
larger of its two node values and $x\le\frac1m$, and by Lemma~\ref{lem:gprops}(i)
\begin{gather*}
\frac{\tilde c(m+1)}{(m+1)m}\le\frac14+\frac{11m+20}{4m(m+1)}\le\frac14+\frac8{m+1},\\
\frac{\tilde c(m)}{m^2}\le\frac14+\frac{10m+9}{4m^2}\le\frac14+\frac8{m+1},
\end{gather*}
while $x\ge\frac1{m+1}$. The segments give $0.94627408\ldots$ and the tail adds at most $\frac1{4\cdot3001}+\frac4{3001^2}<0.0000838$;
with $\pi^2>9.8696044$ this gives $C\le1.0505756$.
(The script \texttt{limit\_cost.py} in the supplementary material does this computation.)

(ii) For $d\ge2$, $\Phi_d(b)=b^{\eu(d)}\prod_{a\mid d}(1-b^{-a})^{\mu(d/a)}$, so
$|\log\Phi_d(b)-\eu(d)\log b|\le\sum_{a\ge1}|\log(1-2^{-a})|<1.25$. The factor $d=1$ contributes
$b_{K,1}\log(b-1)=O(K^2\log b)$. By Lemma~\ref{lem:chord} and Theorem~\ref{prop:bound},
$b_{K,d}\le K\mathcal F_e(e/K)+3$ for even $d=2e\le2K$, and $b_{K,d}\le K\mathcal F_o(d/K)+3$ for odd $3\le d<2K$, where
$\mathcal F_e=\min(g,3)$ on $(0,1]$, and $\mathcal F_o(x)=\min(g(x)+1-\frac x2,\tilde g(x))$ for $x\le1$,
$\mathcal F_o(x)=1-\frac x2$ for $1<x\le2$. (For odd $d\le K$, $\rho_d=K(1-\frac{d}{2K})-\frac12$; for odd $d>K$,
$b_{K,d}=\rho_d\le K(1-\frac d{2K})$.) Both functions satisfy the hypotheses of Lemma~\ref{lem:partial}, by
Lemma~\ref{lem:gprops}; $\mathcal F_o$ is continuous at $1$, where both expressions equal $\frac12$. Hence
$b_{K,d}\le A_1K^2/d+3$, so $\sum_db_{K,d}=O(K^2\log K)$, and Lemmas~\ref{lem:totient} and~\ref{lem:partial} (with $a(n)=\eu(2n)$, $\kappa=4/\pi^2$,
and $a(n)=\eu(n)[n\ \mathrm{odd}]$, $\kappa=2/\pi^2$) give
\begin{align*}
\sum_{d\ge2}b_{K,d}\,\eu(d)&\le K^3\Bigl(\frac8{\pi^2}\int_0^1\mathcal F_e\,x\,dx+\frac4{\pi^2}\int_0^2\mathcal F_o\,x\,dx\Bigr)
+O(K^2\log^2K)\\
&=CK^3+O(K^2\log^2K),
\end{align*}
since $\int_1^2(1-\frac x2)x\,dx=\frac13$. Altogether
$\log C_K(b)\le CK^3\log b+O(K^2\log^2K\cdot\log b)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Suppose $\Xi_b=u/m$ with $u\in\ZZ$ and $m\ge1$. Let $K$ be in the infinite set of Proposition~\ref{prop:nonvan}, write
$\Delta_K(X)=\sum_{j\le K}c_jX^j$ ($c_j\in\QQ$), and put
\[
y_K=m^K\,b^{-G(K)}\,C_K(b)\,\Delta_K(\Xi_b)=\sum_{j\le K}b^{-G(K)}C_K(b)\,c_j\,u^jm^{K-j}.
\]

\emph{$y_K$ is an integer.} Fix $j$ and a prime $p$. If $p\mid b$, then $v_p(c_j)\ge G(K)v_p(b)$ by
Proposition~\ref{prop:badic}, and $C_K(b)\in\ZZ$. If $p\nmid b$: by Corollary~\ref{cor:global},
$C_K(\tau)c_j(\tau)\in\ZZ[\tau^{\pm1}]$. At $\tau=1/b$, $\Phi_d(1/b)=b^{-\eu(d)}\Phi_d(b)$ for $d\ge2$ (as $\Phi_d$ is
self-reciprocal) and $\Phi_1(1/b)=-b^{-1}\Phi_1(b)$; so $C_K(b)=\pm b^{N}C_K(1/b)$ for some $N\ge0$, and
$C_K(b)c_j\in\ZZ[1/b]\subseteq\ZZ_{(p)}$. Hence $b^{-G(K)}C_K(b)c_j\in\ZZ_{(p)}$ for every $p$, i.e.\ it is an integer.

\emph{$y_K$ is not zero}, since $\Delta_K(\Xi_b)\ne0$.

\emph{$|y_K|<1$ for large $K$.} By Propositions~\ref{prop:decay} and~\ref{prop:size},
\begin{align*}
\log|y_K|&\le K\log m-G(K)\log b+\log C_K(b)+\log|\Delta_K(\Xi_b)|\\
&\le\Bigl(C-\frac56-\frac29+o(1)\Bigr)K^3\log b .
\end{align*}
Since $C\le1.0505756<\frac{19}{18}=1.05555\ldots$, the right side tends to $-\infty$. This contradicts $|y_K|\ge1$. \qed

\begin{remark}
The margin is $\frac{19}{18}-C\ge0.00498$ per $K^3\log b$, about $0.47\%$ of the total. Numerically the decay estimate
and the denominator bound are close to the true values (Remarks~\ref{rem:sharp} and~\ref{rem:finite}); the $b$-adic
content bound is not (Remark~\ref{rem:badic}).
\end{remark}

\section{Remarks and numerical data}\label{sec:remarks}

\begin{remark}[Sharpness of the denominator bound]\label{rem:sharp}
For $d\ge2$ the bound $b_{K,d}$ of Theorem~\ref{prop:bound} is the exact multiplicity of $\Phi_d$ in the denominator of
$\Delta_{K,\tau}$ in almost all of our tests. We computed $p$-adic valuations of the coefficients of $\Delta_K(X)$ at
$\tau=1/T$ for integers $T$ and primes $p$ that divide exactly one of the relevant values $\Phi_d(T)$, and divide it
once; these valuations are lower bounds for the multiplicity. They equal $b_{K,d}$ for every $d$ with $2\le d\le2K+1$
at $K=8,12,16$ and for all $145$ values $d\le146$ at $K=72$, and for all but at most one $d$ at $K=35,48,55$. For
$d=1$ the bound is not sharp: the measured multiplicity is $\tilde c'(K)$, e.g.\ $33,61,97$ against $b_{K,1}=36,66,104$
at $K=8,12,16$; this costs only $O(K^2)$. At $\tau=1/2$ itself the odd part of the common denominator of the
coefficients equals $\prod_d\Phi_d(2)^{b_{K,d}}$ up to $6$--$50$ bits for $16\le K\le44$. So at $K$ poles the constant
$C$ is unlikely to be lowered by a better local argument. [Numerical]
\end{remark}

\begin{remark}[Finite $K$]\label{rem:finite}
For $b=2$ we computed $\Delta_K(X)$ exactly over $\QQ$ and $\Delta_K(\Xi_2)$ in interval arithmetic. In units of
$K^3\log2$:
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrr}
\toprule
$K$ & decay & $G/K^3$ & $\log C_K(2)$ & proven & true & true\\
 & & & $/K^3\log2$ & total & content & total\\
\midrule
16 & $-0.2815$ & $0.8633$ & $1.1351$ & $-0.0097$ & $0.8789$ & $-0.0267$\\
24 & $-0.2607$ & $0.8536$ & $1.1039$ & $-0.0104$ & $0.8708$ & $-0.0312$\\
32 & $-0.2505$ & $0.8486$ & $1.0908$ & $-0.0084$ & $0.8671$ & $-0.0278$\\
40 & $-0.2445$ & $0.8456$ & $1.0798$ & $-0.0104$ & $0.8649$ & $-0.0298$\\
48 & $-0.2406$ & $0.8436$ & $1.0751$ & $-0.0091$ & $0.8635$ & $-0.0291$\\
\bottomrule
\end{tabular}
\end{center}
``Proven total'' is decay $+\log C_K(2)/K^3\log2-G(K)/K^3$; ``true'' uses the exact content of $\Delta_K(X)$ (the
$2$-adic valuation and the odd denominator). For each of these $K$ we checked directly that the odd denominators of all
coefficients divide $C_K(2)$ and that their $2$-adic valuations are $\ge G(K)$. The proven total tends to
$C-\frac{19}{18}\approx-0.0050$; the true total seems to tend to about $-0.029$. The analogous checks for
$b=3,4,5,6,7,9,10,12,15,30,210$ and $K\le24$ all pass. [Numerical]
\end{remark}

\begin{remark}[Fewer poles]
One may use $M<K$ poles, $D_M=\prod_{a\le M}(1-w^as)$, in the $K\times K$ determinant. The decay does not change, the
$b$-adic content is at least $(\mu^2-\mu^3/6)K^3$ with $\mu=M/K$ (the same proof), and the denominators decrease. Evaluating
the bound of Theorem~\ref{thm:local} numerically, with the assignment-optimal weights, suggests a limiting total of about
$-0.011$ at $\mu\approx0.95$, roughly twice the margin above. We have not derived the closed form for $M<K$.
[Heuristic]
\end{remark}

\begin{remark}[Other parameters]
For rational $T\ge2$ the root $x>1$ of $x^2-Tx+1$ is either rational, when $T=r+r^{-1}$ with a rational $r=a/c>1$ in
lowest terms (then $x=r$), or a quadratic irrationality, which is a unit only when $T$ is an integer. Theorem~\ref{thm:main}
is the case $c=1$. For $c\ge2$ the construction is the same at $\tau=c/a$, and the $a$-adic places give the content bound
as before, but the negative powers of $\tau$ in the coefficients bring denominators $c^{n}$ with $n$ of order $K^3$,
which the margin cannot absorb. For irrational non-unit $x$ neither the norm argument of \cite{KriL} nor the present one
applies. In particular the method says nothing about the endpoint $T=2$, where $Z(2)=\zeta(3)$ and the scale $\log x$ of
every estimate tends to $0$.
\end{remark}

\begin{remark}[Quadratic units]
Theorem~\ref{thm:local} and Theorem~\ref{prop:bound} are statements about the rational function $\Delta_{K,\tau}$, so
they also lower the denominator constant for $Q=1$ in the setting of \cite{KriL}, from $1.1008$ (the evaluation
sketched in \cite[Remark~4.7]{KriL}; its proved constant is $1.1954$) to $1.0506$ per $K^3\log\eta$, and widen the margin there. The case $Q=-1$ of \cite{Kri26,KriL} has a different list of root types and would need its own
weights. We do not pursue this.
\end{remark}

\subsection*{Supplementary material}
The scripts used for the numerical remarks and for the constant $C$ (\texttt{limit\_\allowbreak cost.py}, \texttt{closed\_\allowbreak form.py},
\texttt{check\_\allowbreak integrality.py}, \texttt{check\_\allowbreak b.py} and the exact determinant code) are
included with the source files. They use python-flint for exact rational and interval arithmetic.

\subsection*{Acknowledgements}
The proof, the computations and the text were produced with the help of Claude (Anthropic), an AI system; an
independent AI referee pass checked the argument and recomputed the constant. Any errors are the author's
responsibility.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} is formalised in Lean~4 with Mathlib. The formal statement is
\begin{center}
\texttt{theorem LucasB.irrational\_Xib \{b :~}$\mathbb N$\texttt{\} (hb :~2~}$\le$\texttt{~b) :~Irrational (Xib b)},
\end{center}
with $\texttt{Xib}\ b=\sum_{n\ge0}b^{3(n+1)}/(b^{2(n+1)}-1)^3$ over $\RR$, and it depends only on the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The construction and the results of \cite{KriL}
that we import are taken from the formalisation of \cite{KriL}, used as a dependency (commit \texttt{daf7bd6}); the new
part has about 4500 lines. The versions are Lean and Mathlib \texttt{v4.35.0}. The code is available at
\url{https://github.com/telaviv/lucas-b-irrationality}.

\begin{center}
\small
\begin{tabular}{ll}
\toprule
Here & Lean\\
\midrule
Proposition~\ref{prop:decay} & \texttt{LucasU.Analytic.decayBound} (with \texttt{LucasB.good\_inv})\\
Proposition~\ref{prop:nonvan} & \texttt{LucasU.NonVan.nonvanishing}\\
Proposition~\ref{prop:old} & \texttt{LucasU.Denom.localBounds}\\
Proposition~\ref{prop:badic} & \texttt{LucasB.BAdic.badicContent}\\
Lemma~\ref{lem:V}(a) & \texttt{LucasB.Even.vge\_Lpoly}\\
Lemma~\ref{lem:E} & \texttt{LucasB.Even.entry\_vge}, \texttt{LucasB.Even.wt\_quot}\\
Theorem~\ref{prop:bound} & \texttt{LucasB.Odd.localBoundsNew}\\
\quad the two caps & \texttt{LucasB.Even.even\_cap}, \texttt{LucasB.Odd.odd\_cap}\\
Corollary~\ref{cor:global} & \texttt{LucasB.integralityNew}\\
Proposition~\ref{prop:size}(ii) & \texttt{LucasB.Cost.costNew} (constant $1.055$)\\
Section~\ref{sec:proof} & \texttt{LucasB.irrational\_Xib\_of}, \texttt{LucasB.CKnew\_recip}\\
Theorem~\ref{thm:main} & \texttt{LucasB.irrational\_Xib}\\
\bottomrule
\end{tabular}
\end{center}

The formal proof differs from the text in the following points; none of them changes a statement used in the proof.
\begin{itemize}
\item The cost bound is proved with the cubic constant $1.055$ in place of $C=1.0505754\ldots$; any constant below
$\frac{19}{18}$ closes the argument, and the formal margin is $\frac1{1800}$ per $K^3\log b$. Lemma~\ref{lem:partial} is
replaced by sums over pieces on which the weight is linear, and $I_o$ is not computed: the intervals
$[\frac1{m+1},\frac1m]$ with $m<30$ are integrated exactly and the range $d\le K/30$ is bounded trivially.
\item The weighted order of Section~\ref{sec:local} is defined algebraically, by $q(\omega(1+u))=\sum_iP_iu^i$ and
$v(P_i)\ge n-i$, without the exponential coordinate. Lemma~\ref{lem:V}(a) is proved by a geometric expansion of
$\tau^{2k+1}/(1-\tau^{2k+1})$ modulo powers of $\varpi$; parts (b) and (c) are not formalised, since for odd $d$ only
the regularity of $\varpi\nu_k$ \cite[\S4]{KriL} is used.
\item Theorem~\ref{thm:local} is not stated in general: the half-integer weights are replaced by integer row and
column weights in the two applications, and the cap $3K$ is proved without the hypothesis $e\le K$.
\item The decay is used in the weaker form $2\sum_{j<K}a_j\ge\frac29(K^3-K)$.
\end{itemize}
The reformulations of Theorem~\ref{thm:main} in the introduction (the Lambert series, the $q$-zeta values and the
sequence $U_n$), the third number of Corollary~\ref{cor:main}, Proposition~\ref{prop:size}(i) and the numerical
remarks of Section~\ref{sec:remarks} are not formalised.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}